\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,enumitem}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Single-spin correlations on the critical Ashkin-Teller line from a free current limit},
pdfauthor={Yan Ru Pei},
pdfkeywords={Ashkin-Teller model, spin correlations, random currents, conformal loop ensemble, critical exponent}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\CR}{\operatorname{crad}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\osc}{\operatorname{osc}}
\newcommand{\one}{\mathbf 1}
\newcommand{\con}{\longleftrightarrow}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\title{\bfseries Single-spin correlations on the critical\\ Ashkin--Teller line from a free current limit}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25765916}{\nolinkurl{https://doi.org/10.5281/zenodo.25765916}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
We give a conditional proof of the scaling dimension \(1/8\) of either spin
in the symmetric square-lattice Ashkin--Teller model on the self-dual line
\(0\le U\le J\). We assume a scaling limit of free dual current supports,
separation of distinct macroscopic clusters and a first layer of
\(\CLE_4\) loops, as specified below from an unrefereed preprint of OpenAI.
Under these assumptions the plus magnetization at the center of a square
is regularly varying with index \(-1/8\). Dividing by this magnetization
at each point gives conformally covariant correlations in Jordan domains
and a plane two-point function \(C|x-y|^{-1/4}\).
We recover the partition of small disks from the limiting supports by
ruling out nearby strands joined only far away. A comparison of two
cluster representations then permits replacing each disk by a single spin.
\end{abstract}

\section{The reduction}

Consider two spins \(\sigma,\tau\in\{-1,1\}\) at each site, with probability
proportional to
\[
 \exp\sum_{ij}\big[J(\sigma_i\sigma_j+\tau_i\tau_j)
                 +U\sigma_i\tau_i\sigma_j\tau_j\big],
 \qquad \sinh(2J)=e^{-2U},\qquad 0\le U\le J .
\]
The sum runs over nearest-neighbor bonds. Fix the couplings and put
\(c=\sqrt{1+e^{4U}}\in[\sqrt2,2]\).
Alcalde L\'opez, Heeney and Lis \cite[pp.~15--16, Conjectures~1.2--1.3
and the discussion after Proposition~1.13]{AHL} propose passing from
height and current convergence to conformal covariance of single-spin
correlations. We implement such a passage for separated points, using
only the free current and an explicit estimate on distinct clusters.
Convergence of a magnetization field is outside our claim.

We use the coordinates of \cite{P}. The square lattice has vertices
\((i,j)\in\Z^2\) with \(i+j\) even and steps \((\pm1,\pm1)\).
A lattice domain consists of a simple lattice polygon and all vertices
and edges it encloses. Write \(\Lambda_s\) for the largest such domain
in \([-\lfloor s\rfloor,\lfloor s\rfloor]^2\), \(s\ge2\), and
\(\Lambda=(-1,1)^2\). With both spins fixed to \(+\) on the boundary cycle put
\[
 m(s)=\E^+_{\Lambda_s}\sigma_0,\qquad
 \langle\,\cdot\,\rangle=\lim_{R\to\infty}\E^+_{\Lambda_R}[\,\cdot\,]
\]
where the latter limit is taken at fixed lattice sites.
For a bounded Jordan domain \(D\) take lattice domains \(D_n\) such that
\(n^{-1}\partial D_n\) admits parametrizations converging uniformly to a
parametrization of \(\partial D\), and \(n^{-1}D_n\) eventually contains
every compact subset of \(D\). Distances in the continuum are Euclidean.

\paragraph{Free current hypotheses.}
On each such approximation let \(N\) be the free dual current of
\cite[Section~2.2]{OAI}, defined in Section~\ref{sec:laws}.
Draw its clusters by straight segments on scale \(1/n\).
We assume the following statements.
\begin{enumerate}[label=\textup{(H\arabic*)},ref=H\arabic*]
\item\label{H1} The collection of compact supports converges in law to a
conformally invariant family \(\cF_D\) of pairwise disjoint connected
compact sets strictly inside \(D\), finite above every positive diameter.
Use Hausdorff distance between collections in the Hausdorff metric on
compact sets, after adjoining all singletons in a common compact box.
\item\label{H2} For \(b>0\), let \(\Delta_n(b)\) be the least distance
between distinct \(N\) clusters both of diameter at least \(b\), with
empty minimum \(+\infty\). For each \(b>0\),
\[
 \lim_{\eta\downarrow0}\limsup_{n\to\infty}\Prob[\Delta_n(b)\le\eta]=0 .
\]
\item\label{H3} There is an outermost \(\CLE_4\) in \(D\).
For each loop, with Jordan interior \(V\), one member of \(\cF_D\)
contains \(\partial V\) and lies in \(\overline V\). Every member lies
in some such \(\overline V\). The carpet
\(\cA_D=\overline D\setminus\bigcup V\) is the thin two-valued local
set with labels \(\pm\pi\) for a zero-boundary Gaussian free field
with covariance \(-\log|z-w|\) plus a regular part. It has zero area
in \(D\). Given the labelled set the field is the bounded function
of these labels plus independent zero-boundary fields in the holes.
\end{enumerate}

These hypotheses specify the part we use of the proposed limit in
\cite[Theorem~2.3, Definition~2.1 and Lemma~7.6]{OAI}, together with
the exclusion of duplicate precursors at the end of the proof of
\cite[Proposition~9.7]{OAI}. In the recursive construction there, the
first carpet is exposed, then one set is retained in each hole, including
its rim, and the construction restarts in the remaining holes.
Conformal invariance follows in that description from the canonical
two-valued sets of the field \cite{ASW,AS}. The collection metric
permits two approximations to the same member. In the subsequential
representation of Proposition~9.7, a violation of \ref{H2} would give,
by compactness, two intersecting positive-diameter limits. Disjointness
forces equality, precisely the case requiring the exclusion of duplicates.
We assume \ref{H2} explicitly. The preprint is unrefereed and we do
not verify its convergence or duplicate-exclusion arguments here.

\begin{theorem}\label{thm}
Assume \ref{H1}--\ref{H3}. For every \(\lambda>0\),
\[
 \lim_{n\to\infty}\frac{m(\lambda n)}{m(n)}=\lambda^{-1/8}.
\]
For \(k\ge1\) fixed and \(x_i/n\to z_i\) distinct in \(D\),
\[
 \lim_{n\to\infty}\frac{\E^+_{D_n}\prod_{i=1}^k\sigma_{x_i}}{m(n)^k}
 =F_D(z_1,\dots,z_k).
\]
The limit is given by the disk probabilities in \eqref{disklimit} and satisfies
\[
 F_D(z)=\prod_{i=1}^k |g'(z_i)|^{1/8}\, F_{D'}(gz)
\]
for every conformal bijection \(g:D\to D'\) of bounded Jordan domains.
In particular \(F_D(z_1)=(\CR(\Lambda,0)/\CR(D,z_1))^{1/8}\), where
\(\CR\) denotes conformal radius.

For distinct \(z_i\) in the plane and \(x_i/n\to z_i\),
\[
 \lim_{n\to\infty}\frac{\langle\prod_{i=1}^k\sigma_{x_i}\rangle}{m(n)^k}
 =F_{\C}(z)=\lim_{R\to\infty} F_{B(0,R)}(z).
\]
Odd products vanish in the plane. Even limits are positive, and
\(F_{\C}(x,y)=C|x-y|^{-1/4}\) with \(0<C<\infty\) independent of direction.
Convergence is locally uniform away from coincidences and, in a domain,
away from the boundary.
\end{theorem}

Regular variation leaves room for a slowly varying factor in \(m\).
The product \(P=\sigma\tau\), called the polarization, has its own exponent
\cite{P}. We use only finite-volume estimates from that paper.

\paragraph{Comparison with earlier results.}
At \(U=0\) one has two independent Ising models, with spin correlations
treated by Chelkak, Hongler and Izyurov \cite{CHI}. At \(U=J\) the four
spin pairs are Potts colors and \(\sigma\) groups them in pairs.
See Chen et al.\ \cite[Theorem~1.2 and Proposition~1.3]{CDH},
Chen and Xia \cite[Theorem~2.2]{CX} and \cite[Theorems~1.1 and~1.3]{PQ}
for exponents and correlation limits at this endpoint.
For free boundary conditions Av\'erous et al.\ \cite[Theorem~1.2]{Four}
prove the loop limit for the four-state random-cluster model.
Their Corollary~1.3 concerns connectivity partitions. Its normalization
cannot apply literally to all partitions with singleton blocks, as one
sees by taking just one point.

Aru and Lupu \cite[Theorem~5.17 and Conjecture~5.19, pp.~69--70]{AL}
compute a continuum two-point function related to the predicted spin
limit on part of the line. We give a prescription in terms of separation
by current supports and leave its comparison with their formula open.
Av\'erous et al.\ \cite[Section~1.5.2, reference~{[3]}]{Height}
announce work on conformal invariance of the planar Ashkin--Teller model.

\paragraph{Why disks enter.}
A ring with a small slit can approach a circle without ever separating
its center from the exterior. We show that strands of a macroscopic
current cluster which approach each other must typically be connected
nearby. A local failure would yield two distinct nearby clusters at
bounded cost, in conflict with \ref{H2}. We can then read off which
disks communicate in the complementary percolation. The single-disk
probability is a carpet hitting probability. To replace each disk by
a point we compare its crossing sign with the central spin by conditioning
on a connection through successive annuli. For a related use of
conditioning and loop limits for FK-Ising connectivities see Camia
and Feng \cite[Section~3]{CF}. Here the sign lives in one percolation
and we do the conditioning in a different representation with two
coupled percolations.

\section{The current and its complement}\label{sec:laws}

Given \(P\), the Ising coupling of \(\sigma\) on \(ij\) is
\(J(1+P_iP_j)\). Draw Edwards--Sokal edges \(W\) for this spin
\cite{ES,P}. Given \((\sigma,\tau)\), the edges open independently with
probability \(1-e^{-4J}=2/(c+1)\) where both spins agree and are closed
elsewhere, with the boundary cycle wired open. Given \((P,W)\), the
\(\sigma\) signs are independent and fair on the components except for
the boundary sign \(+\). Indeed the three bond weights for both spins
agreeing, both disagreeing and one agreeing, divided by \(e^{-U}\), are
\(c+1,c-1,1\). The open term has weight \(2\) on double agreement.
Summing the signs gives, up to a constant,
\[
 2^{\kappa(W)+|W|}(c-1)^{\#\{ij\notin W:P_i=P_j\}},
\]
with \(P\) constant on each cluster and \(+\) on the boundary.
Here \(\kappa\) counts components including isolated vertices.
This is the law of \((P,\omega)\) in \cite[Sections~2 and~4.1]{P}.

The weak dual has vertices in the bounded faces and edges across
nonboundary edges. Take \(N\) to consist of the duals of closed \(W\) edges.
To check its law, assign independent fair signs \(s\) to its components.
The bounded faces of the open subgraph correspond to the components of \(N\). Euler's formula gives \(\kappa(N)=|W|-|V_{\rm primal}|+\kappa(W)\)
since all boundary edges are open. After assigning signs only the factor
in \(c-1\) remains, subject to \(P\) agreeing on open edges and \(s\)
agreeing across closed ones. Thus simultaneous disagreements are forbidden.
Summing over \(W\) gives weights \(1\) on double agreement and \(1/c\)
on a single disagreement after rescaling. Given \(P,s\), the choices at
different dual edge pairs are independent. An edge of \(W\) is forced open
on dual disagreement, forced closed on primal disagreement, and opens
with probability \(1/c\) on double agreement. These are exactly the
complementary probabilities for the free dual current in
\cite[Section~2.2, after (2.3)]{OAI}, with the primal boundary open.
On double agreement the two source currents are both closed with probability \(2/c-1\), which vanishes at \(U=J\). In particular \(W\) is the
complement of the free dual one. For the spin coupling see Lis
\cite{Lis} and \cite[Section~2.3]{AHL}.

An open \(W\) edge has color \(q\) if its endpoints have \(P=q\).
Order configurations by increasing \(P\), adding \(+\) edges and deleting
\(-\) edges. We use \cite[Lemmas~2.2--2.4]{P}. Positive association and
monotonicity in prescribed data hold when prescribing the endpoints of
each prescribed edge as well. For either color, the probability of a
surrounding circuit in a square annulus of fixed ratio is bounded below
uniformly at large lattice scales, even given data inside and outside
the annulus. We always allow fixed proportional margins. The same
bounds hold on finite graphs containing the annulus with the displayed
weight. In particular we can force edges outside the annulus open,
averaging the conditional bounds over their endpoint signs. In the
spin law this amounts to requiring both spins to agree across each
forced edge. The crossing input there is \cite[Theorem~16.4]{DKLM}.

\begin{lemma}[Local connections]\label{local}
Assume \ref{H2}. In scaled coordinates fix \(K\Subset D\) and \(b,d>0\).
The probability that one \(N\) cluster of diameter at least \(b\) has
vertices \(u,v\in K\) with \(|u-v|\le\eta\) and no joining path inside
\(B(u,d)\) tends to zero in the order \(\lim_{\eta\downarrow0}\limsup_{n\to\infty}\).
\end{lemma}

\begin{proof}
We use a monochromatic separating walk and a circuit, related to the
buffered separation argument in \cite[Lemma~3.10]{OAI}. Cover \(K\)
by finitely many small squares so that each sufficiently close pair
belongs to one square of radius \(h\). Write \(Q_j\) for its concentric
enlargement to radius \(jh\). Take \(Q_{100}\Subset D\) with diameter
less than \(\min(b/2,d)\). Choose a rectangular array \(L\) in the dual
lattice axes containing \(Q_{40}\) and contained in \(Q_{90}\), and
restrict the graph to edges between its vertices.

Reveal the pattern of \(P,W\) through \(Q_3\), including endpoints.
List the close pairs in \(Q_1\) for which each vertex has an \(N\) arm
out of \(Q_2\). A violating pair is on this list and disconnected in
\(L\). We have yet to test the disconnection.
For \(q=\pm\), let \(Y_q\) mean that some listed pair has a closed primal
walk with different winding parities about its two vertices, using only
\(W\) edges of color \(q\) over \(L\) and arbitrary edges elsewhere.

Disconnection implies \(Y_+\cup Y_-\). Indeed the edge boundary in the
full dual lattice of the component in \(L\) of one endpoint gives a
finite even primal graph. A dual path between the endpoints crosses it
an odd number of times, so some circuit separates them modulo two.
Its pieces over \(L\) are monochromatic \(W\) arcs, or a whole circuit.
In the former case close each arc by a path on exterior edges, which
are connected since \(L\) is rectangular. The removed and added exterior
pieces form a cycle modulo two with equal winding parities at the pair,
as they miss a short path between the endpoints. Thus some completed
walk still separates.

Conditionally on the pattern, \(Y_+\) increases and \(Y_-\) decreases.
By association and the circuit bound, the probability of \(Y_q\) together
with a circuit of color \(q\) surrounding \(Q_5\) in \(Q_{12}\) is at least
\(p\Prob(Y_q\mid\text{pattern})\), \(p>0\). On this intersection the
witnessing pair is disconnected globally. A path cannot cross the circuit,
and within it would have to cross a \(W\) edge of the separating walk.
The clusters have diameter at least \(h/2\). Summing over colors and
averaging bounds the probability in this square by \(2/p\) times the
probability in \ref{H2} with \(b=h/2\), proving the lemma.
\end{proof}

Under \ref{H1}--\ref{H2} every subsequence admits a further coupling with
almost sure convergence of the collections and the following property.
For \(K,b,d\) as above, all sufficiently close vertices in \(K\) of the
same cluster of diameter at least \(b\) are eventually joined within
distance \(d\) of the first. The closeness threshold may be random.
Indeed include as coordinates the minimum distance of a violating pair,
truncated at one, taking one for an empty minimum. Use a compact exhaustion
and countably many rational scales. Each limiting coordinate is positive
almost surely by Lemma~\ref{local} and the open-set bound at zero.
Apply the Skorokhod representation theorem after joint subselection
in the compact hyperspace and the product of intervals, and restore
the discrete data by conditioning.

\section{Separating the disks}

Take disjoint closed disks of radii \(t_i>0\) about the points \(z_i\)
compactly inside \(D\). Center the discrete disks at \(x_i/n\). For
this test only open all primal edges internal to each disk, thereby
contracting its vertices for connectivity in \(W\). Indeed each vertex
can step towards its center in lattice coordinates. Let \(\cH_n\) be the
event that in the resulting partition of the disks and the boundary
label \(0\), every part except the boundary part contains evenly many disks.

Two labels are separated precisely when some closed \(N\) walk avoiding
crossings of added edges has different winding parities at the two centers,
using an exterior point for \(0\). Such a walk prevents connection.
Conversely take the edge cut of an augmented component containing one
label and missing the boundary and the other label. Its dual is even
and includes no dual of a boundary edge. By crossing parity one circuit
works. The walk stays clear of the open disks of radii \(t_i-O(1/n)\).
Conversely clearance \(t_i+O(1/n)\) suffices, by the edge lengths.

For each pair of labels let \(S(t)\), \(t=(t_i)\), be the event that
\emph{one} support in \(\cF_D\) has in every positive neighborhood
a closed polygonal walk in \(D\) avoiding all closed disks and separating
the pair modulo two. Rational polygons with strict clearances and a
countable enumeration above positive diameters give measurability.
For related odd-winding tests see Aru and Lupu
\cite[Section~2.6, Lemmas~2.13 and~2.17, Corollary~2.14]{AL}.
We use neighborhoods to avoid further hypotheses on the boundaries
of the limiting supports.

In the coupling of Section~\ref{sec:laws}, shifting every radius by
\(\varepsilon>0\) sufficiently small, we have
\[
 \one_{S(t+\varepsilon)}
 \le\liminf_n\one_{\{\text{discrete separation}\}}
 \le\limsup_n\one_{\{\text{discrete separation}\}}
 \le\one_{S(t-\varepsilon)} .
\]
For the last bound, discrete witnesses have diameter bounded below
since they wind around at least one disk. Pass to a convergent subsequence
of their clusters. The walks qualify in every fixed neighborhood of the
limit, allowing for moving centers. For the first bound, take clusters
converging to the witnessing support by \ref{H1}. Choose \(d\) smaller
than a tenth of both \(\varepsilon\) and its boundary clearance. Use the
local connection property for this \(d\) in a compact neighborhood, with
\(b\) half the diameter of the support. Choose a witnessing polygon
within a tenth of both \(d\) and the random closeness threshold.
Subdivide into pieces shorter than this same tolerance and approximate
the division points by vertices of the discrete cluster, closing at
the starting vertex. Join consecutive vertices within distance \(d\)
by the local property. Under piecewise parametrization straight homotopy
to the polygon preserves winding and leaves sufficient clearance even
for moving centers.

Each probability \(\Prob(S(t))\) decreases with every radius.
Along \(t_i=a_i t\), \(a_i>0\) fixed, all but countably many \(t\) are
continuity points simultaneously for every pair. At such radii the two
bounds agree almost surely as \(\varepsilon\downarrow0\), by comparison
with shifts of \(t\) by \(\varepsilon/\min a_i\). Hence the limiting
tests define a partition and
\[
 \Prob(\cH_n)\longrightarrow H_D((t_i),z),
\]
the probability of the same parity condition for that partition.
It increases under enlargement of disks since mergers preserve the condition.

For one disk this gives, at common continuity radii,
\begin{equation}\label{hit}
 H_D(t,z)=\Prob[\dist(z,\cA_D)\le t],\qquad h(t)=\Prob[\dist(0,\cA_\Lambda)\le t].
\end{equation}
Indeed under \ref{H3} if the distance exceeds \(t\), the surrounding
Jordan rim in a support gives approximating polygons with clearance.
If the open disk meets the carpet, then for each support the disk has
a point outside its containing closed Jordan interior, by the two-sided
property of a Jordan curve. Join that point to the exterior missing
the closed interior with positive clearance, and to the center within
the disk. This prevents separation in arbitrarily small neighborhoods.

\section{One marked sheet}

We work in lattice units. Following Pfister and Velenik \cite{PV} and
Chayes and Machta \cite{CM}, introduce two edge sets \(\nu,\nu'\)
called sheets. Expand the bond weight as
\[
 \sum_{i,j=0}^1 a_{ij}\one_{\{\sigma\text{ agrees}\}}^i
 \one_{\{\tau\text{ agrees}\}}^j,\qquad
 (a_{ij})=\begin{pmatrix}c-1&2-c\\2-c&2(c-1)\end{pmatrix}.
\]
Use \(i,j\) as edge states and sample \(W\) independently of the sheets
given the spins. Each sheet carries independent cluster signs of its
spin, with wired boundary sign \(+\), and the two sign families are
conditionally independent. In particular
\[
 m(s)=\Prob^+_{\Lambda_s}[0\con\partial\Lambda_s\text{ in }\nu]
     =\Prob^+_{\Lambda_s}[0\con\partial\Lambda_s\text{ in }W].
\]
Write \(E_s\) for the edges of \(\Lambda_s\), \(E'_s\) for those off
the boundary cycle. Given the sheets off \(E'_s\), the conditional law
inside is \(\Prob^\zeta\) with weight
\[
 2^{\kappa_\pi(\nu)+\kappa_{\pi'}(\nu')}\prod_{e\in E'_s}a_{\nu(e)\nu'(e)} .
\]
Here \(\zeta=(\pi,\pi')\) are the two boundary partitions by exterior
connections and each count identifies the corresponding classes.
Indeed the original counts differ by exterior constants. Write \(0,w\)
for free and fully wired partitions in both sheets.

By \cite[Lemma~5.1 and Corollary~5.4]{P} the sheets are positively
associated even after edge conditioning and increase with wiring.
Each has a uniform circuit bound as in Section~\ref{sec:laws} and a
positive lower bound on joining boxes of radius \(r\) separated by
\(3r\) to \(Kr\) in maximum norm, in a tube of width \(2r\) on either
side of the segment between centers. Constants may depend on \(K,c\).
We use these bounds with fixed margins at sufficiently large scales.

\begin{lemma}[Comparison across an annulus]\label{comp}
For \(S\ge8r\), the probabilities of any pattern of both sheets on
\(E_r\) under any two partitions at \(S\) differ by at most a constant
factor. In a larger box, conditioning on such a pattern of positive
probability changes probabilities of sheet events off \(E'_S\) by at
most the same factor.
\end{lemma}
\begin{proof}
The second assertion follows from the first by Bayes' rule and averaging
over partitions. For the first, encode the wirings by extra edges of
unit weight between all pairs of boundary vertices in each sheet.
Write \(Z(z,\xi)\) for the weight summed over intermediate edges at
fixed extra edges \(z\) and pattern \(\xi\) in \(E_r\).
It is log-supermodular by the four functions theorem of Ahlswede and
Daykin \cite{AD}, since the cluster factors are log-supermodular and
\(a_{00}a_{11}\ge a_{10}a_{01}\). At \(c=2\) use the sublattice of
coincident sheets on ordinary edges. With \(0,1\) denoting all closed
and all open, respectively,
\[
 X(z,\xi)=\frac{Z(z,\xi)Z(0,0)}{Z(z,0)Z(0,\xi)}
\]
is at least one and increasing in each argument by the lattice inequality.
Normalizing over \(\xi\) gives comparison with factor \(X(1,1)^2\).

Let \(A_{oi}\) be the spin partition sum with interactions on
\(E'_S\setminus E_r\), where \(o,i\) indicate whether both spins are
constant on the outer boundary and on the inner box respectively
(\(1\) constant, \(0\) unrestricted). Summing in the opposite order,
the fixed-edge factors cancel to give
\(X(1,1)=A_{11}A_{00}/(A_{10}A_{01})\).
In each sum, draw \(W\), forcing the contracted edges open.
With probability bounded below it has a circuit surrounding \(\Lambda_r\)
inside \(\Lambda_{2r}\), by the colored circuit bound. Cut at the
innermost such circuit \(\gamma\). Its selection is determined on and
inside it, by planarity. Both spins are constant there on the circuit,
and changing either common value preserves each side's sum by symmetry.
Thus
\[
 A_{oi}\asymp\sum_\gamma I_i(\gamma)O_o(\gamma)
\]
with interior and exterior weights, assigning the circuit to the interior.
The ratio \(p(\gamma)=O_1(\gamma)/O_0(\gamma)\) is the probability
that both spins are constant on the outer boundary with \(\gamma\)
contracted. It increases under enlargement of the contracted interior.
Indeed the boundary event has indicator
\(\prod_{x\in\partial\Lambda_S}\frac{(1+\sigma_x\sigma_{x_0})(1+\tau_x\tau_{x_0})}{4}\)
for a fixed boundary vertex \(x_0\), and contraction amounts
to increasing ferromagnetic couplings to infinity. Apply the second
Griffiths inequality for spin products \cite{GKS}.

Consequently \(X(1,1)\lesssim p(\partial\Lambda_{2r})/p(\partial\Lambda_r)\).
In the law defining the denominator seek an innermost \(W\) circuit
around \(\Lambda_{2r}\) within \(\Lambda_{4r}\). It exists at bounded
cost, and conditionally the outer probability is at least the numerator
by the same cut. This proves the assertion.
\end{proof}

\paragraph{An arm to a marked class.}
Write
\(q(a,s)=\Prob^w[\Lambda_a\con\partial\Lambda_s\text{ in }\nu]\)
at radius \(s\). All unqualified connections in this section are in
\(\nu\). Mark one class \(A\) of \(\pi\) meeting an endpoint of \(E'_s\).
Using fair signs on the clusters including the marked one, put
\[
 u_a(\zeta)=\Prob^\zeta[\Lambda_a\con A],\qquad
 K_f(\zeta)=\E^\zeta[f\sigma_A].
\]
Here \(f\) is a function of \(\sigma,W\) in \(\Lambda_a\), bounded by
one and odd in \(\sigma\) for fixed \(W\). Write \(p=\sigma_0\).
We include \(A\) in the notation \(\zeta\) when a mark is present.
An absent or inaccessible mark contributes zero. Conditional on
\(\sigma_A=e\), the mean of \(f\) is \(eK_f\), even with one exterior
\(\tau\) sign fixed. Indeed global \(\tau\) reversal preserves the
conditional law of \(W\) and \(f\). Fixing one sign in a sheet also
leaves its edge law unchanged. If the marked cluster misses the block,
flip every first-sheet cluster meeting the block. All spins \(\sigma\)
in it reverse and its internal \(W\) transition probabilities are
unchanged. Thus \(|K_f|\le u_a\).

For \(s\ge16a\) we have
\begin{equation}\label{arm}
 m(2s)\asymp m(s),\qquad
 m(a)u_a(\zeta)\asymp K_p(\zeta)\le m(a)u_a(\zeta),\qquad
 q(a,s)\asymp m(s)/m(a).
\end{equation}
Indeed \(m\) decreases by Griffiths monotonicity under boundary pinning.
In the wired box of radius \(2s\), the probability of an internal arm
from zero to \(s/8\) is at least a constant times \(m(s)\), by
Lemma~\ref{comp} at \(s\). Intersect with a circuit between \(s/16\)
and \(s/8\) and a path from \(\Lambda_{s/16}\) to the outer boundary.
The latter has positive probability uniformly by the tube bound in a
larger box and wiring the cut. Association glues the paths and proves
doubling. Now \(K_p=\Prob^\zeta[0\con A]\). After the last exit
from \(\Lambda_a\) the outer part of the arm uses only exterior edges,
so wiring the cut at \(a\) gives the upper bound. For the lower bound
intersect the event defining \(u_a\) with a circuit between \(a\) and
\(2a\) and an arm from zero to \(2a\). The latter costs at most a
constant factor times the cost in the wired box at \(16a\) by
Lemma~\ref{comp}, so its probability is at least a constant times
\(m(16a)\asymp m(a)\). Use association and specialize to wired
partitions for the last claim of \eqref{arm}.

\begin{lemma}[Loss of boundary dependence]\label{mix}
For \(s\ge16a\) and some \(\gamma>0\),
\[
 \osc_\zeta\frac{K_f(\zeta)}{u_a(\zeta)}\le C(a/s)^\gamma,\qquad
 \osc_\zeta\frac{K_p(\zeta)}{u_a(\zeta)}\le C m(a)(a/s)^\gamma ,
\]
where oscillations use states with \(u_a>0\).
\end{lemma}
\begin{proof}
Reveal the sheets down to an inner cut, carrying both partitions and
marking the class joined to \(A\) in the first sheet. Discard states
where it is absent or inaccessible. The resulting substochastic
kernel \(T\) sends each inner function \(K_f,K_p,u_a\) to its outer
counterpart, by the sign symmetries and the cut law above. Thus the
ratios propagate by the probability kernel
\(\widehat T(\zeta,J)=T(\zeta,J)u_a(J)/u_a(\zeta)\).
We show it dominates a fixed positive multiple of a common law when
\(s=64l\) and the inner cut is \(l\ge16a\).

Under free partitions at \(s\) consider the joint shell \(\xi\) on
\(E_{2l}\setminus E'_l\). Require surrounding circuits \(g,g'\)
in both sheets, chosen deterministically with margins. Each partition
at \(l\) is now fixed by the shell. Any exterior detour can be replaced
between first and last hits of the circuit by a path along it. Mark
the class reaching \(g\) through the shell and call this state \(J(\xi)\).
Whenever \(g\con A\) through the exterior of the inner cut, this is
the actual new state. The same detour argument from the other side
fixes the partitions seen from outside \(E_{2l}\). Given the shell,
the inside and outside are independent by cluster counting. In particular
the conditional chance that \(\Lambda_a\) reaches \(g\) and \(g\) reaches
\(\partial\Lambda_{32l}\) is
\(u_a(J(\xi))o(\xi)\), with \(o\) the conditional probability of the
second connection.

Integrating this product over circuit shells gives at least
\(c_1 q(a,16l)\). Indeed intersect the two circuits with the internal
arm from \(\Lambda_a\) to \(2l\) and the connection from \(\Lambda_l\)
to \(32l\). Both paths meet \(g\). Use positive association, the
crossing bounds and Lemma~\ref{comp} at \(16l\) for the internal arm.
The integral of \(u_a(J)\) alone over circuit shells is at most
\(q(a,l)\le Cq(a,16l)\) by wiring and \eqref{arm}.
Keeping only shells with \(o\ge c_2\) and \(u_a(J)>0\) therefore leaves
mass at least \(c_1 q(a,16l)/2\) for \(u_a(J)\), for \(c_2>0\) small.

Under any outer state \(\zeta\) each retained shell has probability at
least a constant times its free probability by Lemma~\ref{comp}.
Given it, \(g\) reaches \(32l\) with probability at least \(c_2\)
by monotonicity in the wiring. A first-sheet circuit between \(16l\)
and \(32l\) has probability bounded below. Finally \(\Lambda_{16l}\)
reaches \(A\) with conditional probability at least \(c_3u_{16l}(\zeta)\)
by the second part of Lemma~\ref{comp}, averaging over completions of
the shell in \(E_{2l}\) and using last exit from \(\Lambda_{16l}\).
By association these events attach \(g\) to \(A\) with probability
at least \(c_4u_{16l}(\zeta)\). Since
\(u_a(\zeta)\le q(a,16l)u_{16l}(\zeta)\) by wiring,
\(\widehat T\) dominates a fixed multiple of the normalized image under
\(J\) of the retained free shell law weighted by \(u_a(J)\).

Thus each step contracts oscillation by a fixed factor less than one.
Use integer scales \(16a\cdot64^j\) up to \(s\), first revealing down
to the largest scale that fits with a margin of two lattice units.
The starting bounds \(1,m(a)\) on the absolute ratios give the lemma.
\end{proof}

\begin{proposition}[Common exterior factor]\label{factor}
Let \(k\) disjoint translates of \(\Lambda_s\) lie strictly inside a
plus domain \(D_*\), with \(a\ll s\le n\). Let \(f_i\) be block functions
as above in the translated \(\Lambda_a\)'s. Write
\(\kappa_i=\E^+_{\Lambda_n} f_i/q(a,n)\) after recentering.
There exist \(\gamma'>0\) and a number \(0\le L\le q(a,s)^k\),
independent of the functions, such that
\[
 \left|\E^+_{D_*}\prod_i f_i-L\prod_i\kappa_i\right|
 \le C_k (a/s)^{\gamma'} q(a,s)^k .
\]
For all \(f_i\) central spins the right side gains a factor \(m(a)^k\).
\end{proposition}
\begin{proof}
Let \(B\) require each \(\Lambda_a\) to reach its own \(s\) boundary
in \(\nu\). Successive wiring gives \(\Prob(B)\le q(a,s)^k\).
On any event \(Y\) of the \emph{two sheets} off the inner \(E_a\)'s,
the absolute expectation of \(\one_Y\prod f_i\) is bounded by
\(\Prob(Y\cap B)\). On failure flip all first-sheet clusters at the
first failing block which meet its inner box. They cannot meet any
other block or the boundary. The internal \(W\) kernels are unchanged.
No exterior observations of \(W\) are prescribed. For central spins
the sign average requires each mark to reach its own \(a\) boundary,
giving the additional \(m(a)^k\) by successive wiring since \(B\)
depends only on exterior edges.

Seek circuits in both sheets in each box in disjoint dyadic annuli
from \(s\) down to \(\sqrt{as}\), with proportional margins.
Even given the other annuli and \(B\), each trial has probability
bounded below by conditional association and the circuit bounds.
Thus failing to find both circuits in some box costs at most
\(C_k(a/s)^\delta\Prob(B)\) on \(B\), for some \(\delta>0\).

Reveal from outside through the first successful shell of each box.
Given these data \(\Xi\), the interiors at their inner cuts are independent.
Indeed in each sheet only the class reaching its circuit can connect
to other boxes or the outer boundary. Hence the cluster counts split
into local counts plus a constant. Let \(\zeta_i\) mark the class
reaching the first-sheet circuit \(g_i\). Given the circuit signs, the
local means are \(\sigma(g_i)K_{f_i}(\zeta_i)\), since the second
sign has no effect. Interior connections cannot merge distinct exterior
circuit classes. Averaging the first signs gives
\(G\prod_i K_{f_i}(\zeta_i)\), where \(G\) requires an even number
of \(g_i\)'s in every exterior first-sheet cluster off the boundary.
Take
\[
 L=\E[\one_{\{\text{success}\}}G\prod_i u_a(\zeta_i)] .
\]
On success \(G\prod_i u_a(\zeta_i)\le\Prob(B\mid\Xi)\), since each
surviving circuit reaches another or the boundary.
At each cut the corresponding \(\kappa_i\) is an average of
\(K_{f_i}/u_a\) by the same kernel applied in the reference box.
Use Lemma~\ref{mix} in the product, with cut radii at least a fixed
multiple of \(\sqrt{as}\). The resulting error is bounded by
\(C_k(a/s)^{\gamma/2}L\), with the additional \(m(a)^k\) for spins.
Together with the failure estimate this proves the assertion.
\end{proof}

\section{Replacing disks by points}

The conditioning here is related to the Ising arguments of
\cite[Definition~2.19, (2.18), Theorem~2.20, Remarks~2.21--2.22,
Propositions~3.1 and~3.16 and Lemma~3.3]{AHL}.
We must pass between two different arm probabilities. For a Euclidean
disk of lattice radius \(r\) centered at zero write
\(A(r,s)=\Prob^+_{\Lambda_s}[\text{disk reaches }\partial\Lambda_s
\text{ in }W]\). For \(16r\le a\ll s\) define \(f\) to be the sign
\(\sigma\) of the unique component of \(W\) restricted to \(E_a\)
meeting both the disk and \(\partial\Lambda_a\), and zero if there
is no such unique component. Use the original edges for this definition.
If \(U_i\) denotes uniqueness at mark \(i\), averaging signs given \(P,W\)
yields
\[
 \E^+_{D_*}\prod_i f_i=\Prob(\cH_n\cap\bigcap_i U_i).
\]
Indeed on uniqueness every path leaving the box from the disk must
use this component. Contracting the disk cannot join two different
escaping components. Thus the partition of the selected components
and boundary agrees with the test partition.

For disjoint \(s\) boxes as above,
\begin{equation}\label{loss}
 0\le\Prob(\cH_n)-\E^+_{D_*}\prod_i f_i
      \le C_k(r/a)^\alpha A(r,s)^k
\end{equation}
for some \(\alpha>0\). Parity requires an arm to each \(s\) boundary
since otherwise a disk is an isolated label. Given exterior \(P,W\)
data, a specified color arm has probability at most \(A(r,s)\), by
extremal comparison with that color wired on the boundary, stopping
at first hit. For minus reverse all colors. Given the arm, a circuit
of the same color in any buffered dyadic annulus between \(r\) and
\(a\) has probability at least a constant given the other annuli.
Apply conditional association, using two decreasing events for minus.
Such a circuit meets every crossing component. Iterating over order
\(\log(a/r)\) disjoint annuli bounds the conditional probability of
nonuniqueness by \(C(r/a)^\alpha\). Sum over colors and failing boxes
and condition successively in the disjoint boxes. The same argument
gives \(\Prob(\cH_n)\le 2^k A(r,s)^k\).

For \(r\) and \(s/r\) sufficiently large,
\begin{equation}\label{A}
 A(r,s)\asymp m(s)/m(r).
\end{equation}
Indeed \(0\con\partial\Lambda_s\) in \(W\) requires a positive exterior
arm after last exit from \(\Lambda_{r/3}\), whose probability is at
most \(A(r,s)\). Given exterior data the inner arm costs at most
\(m(r/3)\) in probability by extremal comparison. Apply \eqref{arm}.
Conversely choose \(a/r\) fixed large enough in \eqref{loss} with
one disk in the reference box, where the outer boundary is already wired and the same circuit estimate applies, so that
\[
 A(r,s)/2\le \E^+_{\Lambda_s} f\le q(a,s)\le C m(s)/m(r).
\]
Here the middle bound uses the first-sheet flip.

Take \(s=\lfloor dn\rfloor\) with \(0<d<1\) small enough for the boxes,
\(r=tn\), \(a=\lfloor Mr\rfloor\), with \(M\) large and \(Mt\ll d\).
Write \(H_n(t)=\Prob(\cH_n)\), \(h_n(t)=A(r,n)\).
Then \(H_n(t)\le C_{k,d}h_n(t)^k\) and
\(\E^+_{\Lambda_n}f=h_n(t)(1+O(M^{-\alpha}))\).
For some doubling exponent \(B>0\),
\begin{equation}\label{compare}
 \left|\frac{\E^+_{D_n}\prod_i\sigma_{x_i}}{m(n)^k}
       -\frac{H_n(t)}{h_n(t)^k}\right|
 \le C_{k,d}\big[M^{-\alpha}+M^{kB}(Mt/d)^{\gamma'}\big].
\end{equation}
To see this, divide Proposition~\ref{factor} for the spins and for the
crossing signs by their respective products of reference expectations.
Both main terms are \(L/q(a,n)^k\). For the spin error use
\(m(a)q(a,s)\le C_d m(n)\). For the sign error use
\(q(a,s)/h_n(t)\le C_d m(r)/m(a)\le C_d M^B\) by
\eqref{arm} and \eqref{A}. Now apply \eqref{loss} and the two preceding
bounds to replace the sign quotient by the disk quotient.
All constants are uniform for large \(n\) at fixed \(t,M\).

Call \(t\) regular if all separation tests and carpet probabilities
in use are continuous there. For regular \(t\), first send \(n\) to
infinity. Under \ref{H1}--\ref{H3} the disk quotient tends to
\(H_D(t,z)/h(t)^k\) by Section~3, with \(h(t)>0\) as shown below.
Take \(M=t^{-\theta}\) with \(0<\theta<\gamma'/(\gamma'+kB)\).
The bound in \eqref{compare} tends to zero as \(t\downarrow0\).
In particular the limsup and liminf of the spin quotient agree and
\begin{equation}\label{disklimit}
 F_D(z)=\lim_{t\downarrow0,\ {\rm regular}}\frac{H_D(t,z)}{h(t)^k}.
\end{equation}
This holds for every converging choice of the scaled sites. Diagonal
selection gives continuity and local uniformity. Nothing about regular
variation was needed in this comparison.

\section{The exponent and conformal covariance}

The conformal radius law we use is the \(\kappa=4\) case of
Schramm, Sheffield and Wilson \cite[Theorem~1]{SSW}.
Aru and Lupu \cite[Proposition~4.2]{AL} give a sharper Euclidean
estimate than we need. We include the argument from \ref{H3} for
\begin{equation}\label{carpet}
 c_1 t^{1/8}\le h(t)\le c_2 t^{1/8}\qquad(t\text{ small}).
\end{equation}
By zero area and conformal invariance, a fixed point \(z\) is almost
surely off the carpet, by Fubini and transitivity of the automorphisms.
Write \(V\) for its hole and put \(L_z=\log(\CR(D,z)/\CR(V,z))\).
Average the field against a smooth probability mollifier near \(z\).
If its variance is \(v\), and the conditional mean and variance given
the labelled set are \(\mu,v'\), then \(|\mu|\le\pi\) by thinness
and \(v'\le v\) by the Dirichlet variational principle, extending test
functions by zero. The Gaussian transform gives
\[
 1=\E\left[e^{-u^2(v-v')/2}\cosh(u\mu)\right].
\]
Eventually the mollifier lies in \(V\), so \(|\mu|=\pi\) and the
difference of the regular parts of the Green kernels gives
\(v-v'\to L_z\). By dominated convergence
\(\E e^{-u^2 L_z/2}=1/\cosh(\pi u)\). This is the transform of the
exit time from \((-\pi,\pi)\) of standard Brownian motion from zero,
by the interval Dirichlet equation. Its survival probability at \(l\)
is \(\frac4\pi\sum_{j\ge0}(-1)^j e^{-(2j+1)^2l/8}/(2j+1)\)
by the Dirichlet heat expansion, hence comparable to \(e^{-l/8}\)
for large \(l\). Koebe's theorem gives
\(\dist(z,\cA_D)\le\CR(V,z)\le4\dist(z,\cA_D)\).
This proves \eqref{carpet} at the center of \(\Lambda\).

Use \eqref{disklimit} for the box \(\Lambda_{\lambda n}\) at its center.
By similarity,
\[
 f(\lambda)=\lim_n m(\lambda n)/m(n)
 =\lim_{t\downarrow0,\ {\rm regular}} h(t/\lambda)/h(t).
\]
By \eqref{carpet}, \(f(\lambda)\asymp\lambda^{-1/8}\) with constants
independent of \(\lambda\). Telescope along a sequence regular at
\(t,t/\lambda,t/(\lambda\mu)\), avoiding a countable set. This proves
\(f(\lambda\mu)=f(\lambda)f(\mu)\) without any rounding convention for
composed dilations. Taking integer powers removes the fixed factors,
so \(f(\lambda)=\lambda^{-1/8}\). Monotonicity also gives regular
variation with real arguments by squeezing, and \(m(n)\to0\).

For fixed \(a_i>0\) the same comparison gives
\[
 F_D(z)=\lim_{t\downarrow0,\ {\rm regular}}
 \frac{H_D((a_i t),z)}{\prod_i h(a_i t)} .
\]
Indeed choose local radii \(na_i t\) and a common block radius
\(\lfloor Mnt\max a_i\rfloor\). Proposition~\ref{factor} uses the same
\(L\) and individual reference factors. The bounds in \eqref{compare}
change by fixed factors by doubling.

Let \(g:D\to D'\) be conformal and bijective. The separating tests
transport to the images of the disks under \ref{H1}. On compact
neighborhoods of a support use uniform continuity in both directions,
approximating image curves by polygons with strict clearance.
Winding parities are preserved by the map on the punctured domains,
with boundary index zero. For small \(t\), each image disk lies
between disks of radii \((|g'(z_i)|\pm\varepsilon)t\).
Use monotonicity of the parity condition and divide by \(h(t)^k\).
Along joint regular radii the two bounds tend to
\(F_{D'}(gz)\prod_i(|g'(z_i)|\pm\varepsilon)^{1/8}\).
Sending \(\varepsilon\downarrow0\) proves covariance. Mapping to the
reference square, where \(F_\Lambda(0)=1\), gives the one-point formula.

\section{Removing the boundary}

For fixed sites the plus limit exists by Griffiths monotonicity under
pinning, and nonnegativity. Odd products vanish there. Indeed averaging
the sheet signs requires a marked first-sheet cluster reaching the
boundary. A union bound and wiring growing boxes about the individual
sites give a bound tending to zero with \(m\).

Fix scaled configurations in a compact set off the diagonals.
Choose \(d>0\) small and \(A>1\) large so that disjoint boxes of radii
\(\lfloor dn\rfloor\) about the marks lie strictly in \(\Lambda_{An}\).
For \(K\ge 2A\) consider any two plus domains containing \(\Lambda_{Kn}\).
For even \(k\) we claim, uniformly for large \(n\),
\begin{equation}\label{plane}
 \left|\E^+_{D_1}\prod_i\sigma_{x_i}-\E^+_{D_2}\prod_i\sigma_{x_i}\right|
 \le C K^{-\beta} m(n)^k
\end{equation}
for some \(\beta>0\).
The sign average requires even parity in every first-sheet cluster
off the boundary, hence also in the boundary cluster by evenness of
\(k\). At any common cut enclosing the marks, the two partitions suffice
for both the inner law and this test. We need no boundary label.

Draw the sheets outside the cut \(S=\lfloor Kn\rfloor\) in each domain.
Put \(l=\lfloor S/32\rfloor\). If \(l\ge\lfloor An\rfloor\), couple the
shells on \(E_{2l}\setminus E'_l\). Each conditional law dominates
a fixed fraction of the same shell law with free partitions at \(S\)
by Lemma~\ref{comp}. Restrict this common submeasure to shells with
surrounding circuits in both sheets between \(5l/4\) and \(7l/4\).
Its mass is bounded below by a positive constant. Draw identical shells
from it with probability equal to this mass and couple the residual
laws arbitrarily. Complete the exterior buffer in each system by its
own conditional law given the shell and earlier history. This leaves
each interior to be drawn by its original kernel even given the joint
history and the success flag, by sequential disintegration.

On a common draw the partitions at \(l\) agree by replacement of
outer detours along the circuits. Couple the remaining interiors
identically. Otherwise repeat with \(S=l\). There are at least
\(\log_{64}(K/A)-O(1)\) attempts on the failure branch. Thus its
probability is at most \(C K^{-\beta}\). Even on this branch each
mark must reach its own box rim internally in \(\nu\), since otherwise
it is alone in its cluster. Successive wiring gives a conditional
bound \(m(\lfloor dn\rfloor)^k\le C_d m(n)^k\). This proves \eqref{plane}.

For odd \(k\) in a plus domain containing \(\Lambda_{Kn}\), parity
also requires an arm from \(\Lambda_{An}\) to \(\partial\Lambda_{Kn}\)
in \(\nu\). By last exit it is an exterior event at \(An\).
Condition there and wire the mark boxes successively. Wiring at \(Kn\)
for the outer arm gives
\[
 0\le\E^+_{D_*}\prod_i\sigma_{x_i}
 \le m(\lfloor dn\rfloor)^k q(\lfloor An\rfloor,\lfloor Kn\rfloor).
\]
For \(K\ge 32 A\), after dividing by \(m(n)^k\) and taking the large
\(n\) limsup, \eqref{arm} and regular variation bound this by
\(C_d(A/K)^{1/8}\). Thus odd continuum products also vanish on exhaustion.

In \eqref{plane} take one box to infinity at fixed \(n\). Approximate
the disk \(B(0,2K)\) by lattice polygons for the other domain, for
instance by staircases along quadrant arcs in lattice axes. They
eventually contain \(\Lambda_{Kn}\). First let \(n\to\infty\) at fixed
\(K\) and apply \eqref{disklimit}, then let \(K\to\infty\). The errors
above prove the plane identity in Theorem~\ref{thm}, locally uniformly
by the same subsequence argument. Disks with any fixed center and radii
tending to infinity work as well. Thus domain covariance gives translation
and rotation invariance and homogeneity of degree \(-k/8\) in the plane.

For two marks at distance of order \(n\), choose \(d>0\) so small that the boxes of radius \(2r\), \(r=\lfloor dn\rfloor\), are disjoint.
Require internal first-sheet arms from each mark to \(2r\), circuits
between \(r\) and \(2r\), and a path joining the two \(r\) boxes.
The arms have probabilities at least a constant times \(m(16r)\)
by Lemma~\ref{comp}. The other events cost bounded factors by the
crossing estimates. Positive association gives a lower bound of order
\(m(n)^2\) on the connection probability, uniform in large exhaustion
boxes. The upper bound follows by wiring the disjoint mark boxes.
This proves \(F_{\C}(x,y)=C|x-y|^{-1/4}\) with \(0<C<\infty\).
Griffiths' product inequality over any pairing gives positivity for
every even \(k\), completing the proof.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry
out separate informal checks of the arguments and draft the manuscript.
These checks do not constitute peer review or formal verification.


\begin{thebibliography}{99}
\bibitem{AD}
R.~Ahlswede and D.~E.~Daykin.
An inequality for the weights of two families of sets, their unions and intersections.
\emph{Z. Wahrscheinlichkeitstheorie verw. Gebiete} \textbf{43} (1978), 183--185.

\bibitem{AHL}
T.~Alcalde L\'opez, L.~Heeney and M.~Lis.
The Ising magnetisation field and the Gaussian free field.
Preprint (2026). \arxiv{2602.05886v1}.

\bibitem{AL}
J.~Aru and T.~Lupu.
Renormalised two-point functions of \(\CLE_4\) gaskets.
Preprint (2026). \arxiv{2604.15146v2}.

\bibitem{AS}
J.~Aru and A.~Sep\'ulveda.
Two-valued local sets of the 2D continuum Gaussian free field: connectivity, labels, and induced metrics.
\emph{Electron. J. Probab.} \textbf{23} (2018), no.~61.
\arxiv{1801.03828v2}. \doi{10.1214/18-EJP182}.

\bibitem{ASW}
J.~Aru, A.~Sep\'ulveda and W.~Werner.
On bounded-type thin local sets of the two-dimensional Gaussian free field.
\emph{J. Inst. Math. Jussieu} \textbf{18} (2019), 591--618.
\arxiv{1603.03362v3}. \doi{10.1017/S1474748017000160}.

\bibitem{Height}
E.~Av\'erous, H.~Duminil-Copin, T.~He, P.~Lammers and I.~Manolescu.
Conformal invariance of the six-vertex model's height function.
Preprint (2026). \arxiv{2610.07454v1}.

\bibitem{Four}
E.~Av\'erous, H.~Duminil-Copin, T.~He, P.~Lammers and I.~Manolescu.
Conformal invariance of the planar four-state Potts model and its random-cluster representation.
Preprint (2026). \arxiv{2610.08507v1}.

\bibitem{CF}
F.~Camia and Y.~Feng.
Conformal covariance of connection probabilities in the 2D critical FK-Ising model.
\emph{Stochastic Process. Appl.} \textbf{189} (2025), 104734.
\arxiv{2411.01467v2}. \doi{10.1016/j.spa.2025.104734}.

\bibitem{CM}
L.~Chayes and J.~Machta.
Graphical representations and cluster algorithms I. Discrete spin systems.
\emph{Physica A} \textbf{239} (1997), 542--601. \doi{10.1016/S0378-4371(96)00438-4}.

\bibitem{CHI}
D.~Chelkak, C.~Hongler and K.~Izyurov.
Conformal invariance of spin correlations in the planar Ising model.
\emph{Ann. of Math.} \textbf{181} (2015), 1087--1138.
\arxiv{1202.2838}. \doi{10.4007/annals.2015.181.3.5}.

\bibitem{CDH}
H.-B.~Chen, H.~Duminil-Copin, T.~He, F.~Jacopin, D.~Krachun, I.~Manolescu and J.~Xia.
Critical exponents for planar random-cluster model with cluster-weight \(q=4\).
Preprint (2026). \arxiv{2605.30030v1}.

\bibitem{CX}
H.-B.~Chen and J.~Xia.
Multi-point functions of a full-plane two-state fuzzy 4-Potts model.
Preprint (2026). \arxiv{2605.31374v2}.

\bibitem{DKLM}
H.~Duminil-Copin, K.~K.~Kozlowski, P.~Lammers and I.~Manolescu.
Gaussian free field convergence of the six-vertex model with \(-1\le\Delta\le-1/2\).
Preprint (2026). \arxiv{2603.06268v1}.

\bibitem{ES}
R.~G.~Edwards and A.~D.~Sokal.
Generalization of the Fortuin-Kasteleyn-Swendsen-Wang representation and Monte Carlo algorithm.
\emph{Phys. Rev. D} \textbf{38} (1988), 2009--2012. \doi{10.1103/PhysRevD.38.2009}.

\bibitem{GKS}
D.~G.~Kelly and S.~Sherman.
General Griffiths' inequalities on correlations in Ising ferromagnets.
\emph{J. Math. Phys.} \textbf{9} (1968), 466--484. \doi{10.1063/1.1664600}.

\bibitem{Lis}
M.~Lis.
Spins, percolation and height functions.
\emph{Electron. J. Probab.} \textbf{27} (2022), no.~35.
\arxiv{1909.07351v3}. \doi{10.1214/22-EJP761}.

\bibitem{OAI}
OpenAI.
The joint scaling limit of critical Ashkin--Teller currents.
OpenAI Math Release preprint, October 6, 2026.
\href{https://github.com/openai/math/blob/4eaee87548250b2682affda7d05d947c05554bae/preprints/The-joint-scaling-limit-of-critical-Ashkin-Teller-currents-October-6-2026/paper.pdf}{PDF at commit \texttt{4eaee87}}.

\bibitem{PQ}
Y.~R.~Pei.
Multi-point spin correlations of the critical four-state random-cluster model on bi-periodic isoradial graphs.
Preprint (2026). \doi{10.5281/zenodo.25023113}.

\bibitem{P}
Y.~R.~Pei.
The polarization exponent on the critical Ashkin--Teller line.
Preprint, version~2 (2026). \doi{10.5281/zenodo.25636410}.

\bibitem{PV}
C.-E.~Pfister and Y.~Velenik.
Random-cluster representation of the Ashkin--Teller model.
\emph{J. Stat. Phys.} \textbf{88} (1997), 1295--1331.
\arxiv{cond-mat/9704017}. \doi{10.1007/BF02732435}.

\bibitem{SSW}
O.~Schramm, S.~Sheffield and D.~B.~Wilson.
Conformal radii for conformal loop ensembles.
\emph{Comm. Math. Phys.} \textbf{288} (2009), 43--53.
\arxiv{math/0611687v4}. \doi{10.1007/s00220-009-0731-6}.
\end{thebibliography}
\end{document}